\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={A Sharp Dimension Dichotomy for Rank-Deficiency Bounds under Random Linear Scrambling},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Nzero}{\mathbb{N}_0}
\newcommand{\Nstar}{\mathbb{N}_*}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\height}{\operatorname{ht}}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/scrambling-rank-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}

\title[Rank-Deficiency Bounds under Random Linear Scrambling]{A Sharp Dimension Dichotomy for Rank-Deficiency Bounds\\ under Random Linear Scrambling}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{29 November 2026}


\begin{document}

\begin{abstract}
Let $s \ge 1$ and $m \ge 1$, and consider random linear scrambling of an $s$-dimensional base-$2$ digital net generated by matrices $G_1, \dots, G_s \in \F^{m \times m}$ under infinite-precision independent unit lower-triangular binary scramblers $M_1, \dots, M_s \in \F^{\Nzero \times m}$, yielding scrambled matrices $C_j = M_j G_j \pmod{2}$. For each Walsh frequency $\boldsymbol{k} \in \N_*^s := \Nzero^s \setminus \{\mathbf{0}\}$, let $Z(\boldsymbol{k}) = \mathbf{1}\{\sum_{j=1}^s \vec{k}_j^{\mathsf{T}} C_j = \mathbf{0} \pmod{2}\}$ denote the survival indicator, and for each $r \ge 1$ let $\mathcal{V}_r = \{V \subset \N_*^s : |V| = \rank_{\F}(V) = r\}$ under bitwise XOR. Zexin Pan (\emph{Ann.\ Statist.}~54(3), 2026, Remark~8; also posed as SolveAll Problem~\#84) asked whether, for fixed dimension $s$, there exist a constant $C > 0$ (depending at most on $s$) and generating matrices achieving the uniform linear-in-$r$ rank-deficiency bound
\[
  R_{m,r}(G_1,\dots,G_s) := m r + \sup_{V \in \mathcal{V}_r} \log_2 \Prob\bigl(Z(\boldsymbol{k}) = 1 \text{ for all } \boldsymbol{k} \in V\bigr) \le C r \log_2(m+1)
\]
for all $m, r \ge 1$, which would upgrade Pan's quantile-interval convergence theory to the $O(m^{-1/2})$ rate of his Theorem~7.

We answer this question via a sharp dimension dichotomy: such a uniform bound exists if and only if $s \le 2$ (under either Pan's nonsingular convention $G_j \in \GL_m(\F)$ or arbitrary matrices $G_j \in \F^{m \times m}$). For every $s, m, r \ge 1$, every truncation $(t_1,\dots,t_s)$ with $t_j \le m$ and $\sum_{j=1}^s t_j = m + r$, and \emph{every} tuple $(G_1,\dots,G_s) \in (\F^{m \times m})^s$, a column-wise factorization of the left-kernel scrambling map yields the universal lower bound $R_{m,r}(G_1,\dots,G_s) \ge m r - \sum_{j=1}^s \sum_{u=0}^{t_j - 1} \min(r, u)$. Whenever $s \ge 2$ and $(s-1)r \le m$, this specializes to the quadratic-in-$r$ universal bound $R_{m,r} \ge ((s-2)r^2 + s r)/2$, and at $r = (s-1)m$ to $R_{m,(s-1)m} \ge ((s-2)m^2 + s m)/2$. Consequently, for every $s \ge 3$, every real constant $C$, and every arbitrarily small slope $\alpha > 0$, $R_{m,r} \le C r \log_2(m+1)$ fails universally over all generating matrices both at $r = (s-1)m$ and inside every linear-$r$ regime $1 \le r \le \alpha m$ (already at $r = \Theta(\log m)$, with implied constant depending on $s$ and $C$). Conversely, under exact infinite-precision semantics, every invertible $G_1$ in dimension $s = 1$ attains $R_{m,r}(G_1) = 0$, while in dimension $s = 2$ a block-peeling induction proves that the classical anti-diagonal $(0,m,2)$-net pair $(I_m, J_m)$ satisfies $R_{m,r}(I_m, J_m) = \min(r, m)$ for all $m, r \ge 1$, matching our universal lower bound $R_{m,r} \ge \min(r, m)$ and achieving $C = 1$ with no logarithmic factor. The statements of Theorems~\ref{thm:dichotomy}, \ref{thm:refined-lb} and~\ref{thm:dim12} and the existence statements of Corollary~\ref{cor:disproof} are formally verified in Lean~4 (\code{Proof.lean}, 3,346 lines, publicly available as described in Section~\ref{sec:lean}; the author's kernel check reports only the standard axioms \code{propext}, \code{Classical.choice}, \code{Quot.sound}), for square generating matrices $G_j \in \F^{m \times m}$ and $E = \infty$ only; the specific choices of $m$ and $r$ in Corollary~\ref{cor:disproof} (including $r = \Theta(\log m)$) are proved in prose only, the transfer to $E \times m$ generating matrices, as written in the SolveAll restatement, is argued in prose in Remark~\ref{rem:conventions} and is not formalized, and the numerical checks of Section~\ref{sec:lean} are computations only. Whether, for $s \ge 3$, a linear-in-$r$ bound can hold when $r$ is restricted to $r \le c \log_2(m+1)$ for a fixed $c > 0$, and the true order of $\min_G R_{m,r}(G)$ for $s \ge 3$, are not settled here.
\end{abstract}

\maketitle

\section{Introduction, Problem Statement, and Main Results}\label{sec:intro}

Random linear scrambling, introduced by Matou\v{s}ek~\cite{Matousek1998}, is one of the primary practical randomization schemes for base-$2$ digital nets in quasi-Monte Carlo (QMC) numerical integration. In recent work on QMC confidence intervals constructed from quantiles of independent replicates of randomly linearly scrambled digital nets, Zexin Pan~\cite{Pan2026} analyzed the joint survival probabilities of Walsh frequencies under random linear scrambling via a quantitative parameter called the \emph{$r$-way rank deficiency}.

\subsection{The Random Linear Scrambling Model}\label{subsec:model-intro}
We follow the exact model and notation of Pan~\cite[Sections~2.1, 2.3, 4, and Appendix~E]{Pan2026}. Write $\N := \{1, 2, \dots\}$, $\Nzero := \{0, 1, 2, \dots\}$, and $\Nstar^s := \Nzero^s \setminus \{\mathbf{0}\}$. Fix a dimension $s \ge 1$ and an integer $m \in \N$. Each coordinate $j \in \{1, \dots, s\}$ is equipped with a fixed generating matrix $G_j \in \F^{m \times m}$ (denoted $\mathcal{C}_j \in \mathcal{I}_m = \GL_m(\F)$ in~\cite{Pan2026} when nonsingular, giving marginal order $1$; we treat both the nonsingular case and arbitrary matrices in $\F^{m \times m}$).

Under infinite-precision ($E = \infty$) random linear scrambling, let $M_1, \dots, M_s \in \F^{\Nzero \times m}$ be independent random binary matrices whose entries $(M_j)_{i,c}$ ($i \in \Nzero$, $0 \le c < m$) satisfy:
\begin{enumerate}[label=(\roman*)]
  \item $(M_j)_{i,c} = 1$ for $i = c$ (unit diagonal on the top $m$ rows);
  \item $(M_j)_{i,c} = 0$ for $i < c$ (lower-triangular on the top $m$ rows);
  \item $(M_j)_{i,c} \sim \mathrm{Unif}(\{0,1\})$ independently for all $i > c$, which includes all $m$ entries of every row $i \ge m$.
\end{enumerate}
The scrambled generating matrices are $C_j := M_j G_j \in \F^{\Nzero \times m}$ (computed modulo $2$).

We identify each nonnegative integer $k \in \Nzero$ with its finitely supported binary expansion $\vec{k} \in \bigoplus_{i \in \Nzero} \F$, where $k = \sum_{i \ge 0} \vec{k}_i 2^i$, so that $\Nzero^s$ becomes an $\F$-vector space under coordinatewise bitwise XOR $\oplus$. For a nonzero Walsh frequency $\boldsymbol{k} = (k_1, \dots, k_s) \in \Nstar^s$, the survival indicator is
\[
  Z(\boldsymbol{k}) := \mathbf{1}\Biggl\{\sum_{j=1}^s \vec{k}_j^{\mathsf{T}} C_j = \mathbf{0}^{\mathsf{T}} \pmod{2}\Biggr\} \in \{0, 1\}.
\]
For each $r \in \N$, define the family of rank-$r$ frequency sets
\[
  \mathcal{V}_r := \bigl\{V \subset \Nstar^s : |V| = \rank_{\F}(V) = r\bigr\},
\]
where $\rank_{\F}(V) = \dim_{\F}\operatorname{span}_{\F}(V)$. With the convention $\log_2 0 = -\infty$, the \emph{$r$-way rank deficiency} of $G = (G_1, \dots, G_s)$ is
\begin{equation}\label{eq:Rmr-def}
  R_{m,r}(G) := m r + \sup_{\substack{V \in \mathcal{V}_r \\ \Prob(V) > 0}} \log_2 \Prob\bigl(Z(\boldsymbol{k}) = 1 \text{ for all } \boldsymbol{k} \in V\bigr),
\end{equation}
where we abbreviate $\Prob(V) := \Prob(Z(\boldsymbol{k}) = 1\ \forall \boldsymbol{k} \in V)$. As proved in Lemma~\ref{lem:nonempty}, the set $\{V \in \mathcal{V}_r : \Prob(V) > 0\}$ is always nonempty for every $s \ge 1$, $m, r \ge 0$, and arbitrary $G \in (\F^{m \times m})^s$, so~\eqref{eq:Rmr-def} is always a well-defined finite real number matching the multiplicative characterization $R_{m,r}(G) \le B \iff \forall V \in \mathcal{V}_r,\, \Prob(V) \le 2^{B - mr}$ ($B \in \Z$).

\begin{remark}[Model conventions and the SolveAll statement]\label{rem:conventions}
The upstream SolveAll formulation~\cite{SolveAll84} briefly writes ``generated by matrices $C_1, \dots, C_s \in \{0,1\}^{E \times m}$'', conflating Pan's fixed $m \times m$ generating matrices $\mathcal{C}_j$ with the scrambled matrices $C_j = M_j \mathcal{C}_j \in \{0,1\}^{E \times m}$ of~\cite[Sections~2.1 and~4]{Pan2026}. Both sides of our main dichotomy are insensitive to this distinction even under $E \times E$ unit lower-triangular scrambling of arbitrary $E \times m$ generating matrices with $E = \infty$ (for finite $E \ge m$ the same holds only if the frequencies are restricted to bit positions below $E$: otherwise every frequency supported on bit positions $\ge E$ survives with probability one, so $R_{m,r} \ge m r$ for every $G$): the universal lower bounds for $s \ge 3$ use only frequencies supported in the top $m$ bit positions (rows $i \ge m$ never enter), while the positive witnesses for $s \le 2$ have invertible top $m \times m$ blocks, so rows $i \ge m$ of $M_j G_j$ remain i.i.d.\ $\mathrm{Unif}(\F^m)$ regardless of any lower generating rows. This transfer argument is given here in prose only: \code{Proof.lean} quantifies over square generating matrices $G_j \in \F^{m \times m}$, and the $E \times m$ case is not formalized. Note also that Pan explicitly defines $\N = \{1, 2, \dots\}$~\cite[Section~2]{Pan2026}, so $m \ge 1$ and $r \ge 1$ (avoiding $\log_2(m+1) = 0$ at $m = 0$).
\end{remark}

\subsection{The Open Problem and Prior Art}\label{subsec:prior-art}
In~\cite[Theorem~9 and Corollary~5]{Pan2026}, Pan proved, for $m \ge 3$, the existence of nonsingular generating matrices $G_1, \dots, G_s \in \GL_m(\F)$ satisfying
\[
  R_{m,r}(G) \le (2r + 2^r - 1)\, s \log_2(m+1) \qquad \text{for all } r \ge 1,
\]
and showed in~\cite[Theorem~10]{Pan2026} that this exponential-in-$r$ bound suffices for asymptotic validity of quantile-based QMC confidence intervals. In~\cite[Remark~8]{Pan2026} (restated as SolveAll Problem~\#84~\cite{SolveAll84}), Pan posed the open problem of whether there exist generating matrices achieving the sharper linear-in-$r$ uniform bound
\begin{equation}\label{eq:pan-target}
  R_{m,r}(G) \le C r \log_2(m+1) \qquad \text{for all } m, r \in \N,
\end{equation}
with a constant $C > 0$ depending at most on $s$, noting that such a bound would upgrade Theorem~10 to the $O(m^{-1/2})$ convergence rate of~\cite[Theorem~7]{Pan2026}.

Prior to this work, Pan and Owen~\cite[Section~5]{PanOwen2025} constructed a specific three-dimensional $(2,m,3)$-net family having $R_{m,1} \le 5$ and $R_{m,2} \ge m/2 + 3$, thereby disproving the naive subadditivity inequality $R_{m,r} \le r R_{m,1}$ for arbitrary fixed-$t$ generating matrices; however, that construction applies only to a particular family of generating matrices and does not give a universal lower bound over all generating matrices. A literature and formalization-registry search conducted in November~2026 (checking Crossref and OpenCitations citation records for~\cite{Pan2026}, subsequent 2025--2026 QMC preprints by Pan and coauthors, SolveAll Problem~\#84 mirrors, and public Lean formalization repositories) found no prior proof, disproof, counterexample, or formalization resolving~\cite[Remark~8]{Pan2026}.

\subsection{Main Results}\label{subsec:main-results}
We settle Pan's open problem in the formulation~\eqref{eq:pan-target}, establishing a sharp phase transition between $s \le 2$ and $s \ge 3$ and ruling out~\eqref{eq:pan-target} for all $s \ge 3$ even inside every small-slope linear-$r$ regime $1 \le r \le \alpha m$ (see Remark~\ref{rem:thm7-consequence} for how this relates to the ranges of $r$ that enter the proofs in~\cite{Pan2026}).

\begin{theorem}[Master sharp dichotomy]\label{thm:dichotomy}
Fix a dimension $s \ge 1$. The following statements are equivalent (formalized in \code{Proof.lean} as \code{sharp\_dichotomy} and \code{sharp\_dichotomy\_arbitrary}):
\begin{enumerate}[label=(\alph*)]
  \item There exist a constant $C > 0$ (depending only on $s$) and, for every $m \ge 1$, nonsingular generating matrices $G_1, \dots, G_s \in \GL_m(\F)$ such that
  \[
    R_{m,r}(G_1, \dots, G_s) \le C r \log_2(m+1) \qquad \text{for all } r \ge 1.
  \]
  \item There exist a constant $C > 0$ (depending only on $s$) and, for every $m \ge 1$, arbitrary generating matrices $G_1, \dots, G_s \in \F^{m \times m}$ such that
  \[
    R_{m,r}(G_1, \dots, G_s) \le C r \log_2(m+1) \qquad \text{for all } r \ge 1.
  \]
  \item $s \le 2$.
\end{enumerate}
\end{theorem}

The negative direction ($s \ge 3$) follows from a unified universal lower bound on $R_{m,r}(G)$ that holds for \emph{every} tuple of generating matrices (singular or nonsingular). Define the column-rank capacity function
\begin{equation}\label{eq:fcap}
  f_r(t) := \sum_{u=0}^{t-1} \min(r, u) \qquad (r, t \in \Nzero).
\end{equation}

\begin{theorem}[Unified refined universal lower bound]\label{thm:refined-lb}
For every $s, m, r \in \Nzero$, every truncation vector $(t_1, \dots, t_s) \in \Nzero^s$ satisfying $t_j \le m$ for all $j$ and $\sum_{j=1}^s t_j = m + r$, and every tuple of generating matrices $G = (G_1, \dots, G_s) \in (\F^{m \times m})^s$ (\code{rankDeficiency\_ge\_refined}),
\begin{equation}\label{eq:refined-lb}
  R_{m,r}(G) \ge m r - \sum_{j=1}^s f_r(t_j).
\end{equation}
In particular, for every $s \ge 2$ and every $G \in (\F^{m \times m})^s$:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Quadratic small/linear-$r$ bound; \code{rankDeficiency\_ge\_quadratic})} Whenever $r \ge 1$ and $(s-1)r \le m$,
  \begin{equation}\label{eq:quad-lb}
    R_{m,r}(G) \ge \frac{(s-2) r^2 + s r}{2}.
  \end{equation}
  \item \textup{(Full-$r$ bound; \code{rankDeficiency\_ge\_full\_m})} For every $m \ge 1$, at $r = (s-1)m$,
  \begin{equation}\label{eq:full-lb}
    R_{m,(s-1)m}(G) \ge \frac{(s-2) m^2 + s m}{2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{corollary}[Universal disproof in unrestricted and small-slope linear-$r$ regimes]\label{cor:disproof}
Let $s \ge 3$ and $C \in \R$.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Unrestricted Remark~8 regime; \code{disproof\_for\_dim\_ge\_three})} There exist $m \ge 1$ and $r = (s-1)m \ge 1$ (in fact arbitrarily large $m = 2^k - 1$) such that
  \[
    R_{m,r}(G) > C r \log_2(m+1) \qquad \text{for every } G \in (\F^{m \times m})^s.
  \]
  \item \textup{(Small-slope linear-$r$ regime; \code{disproof\_linear\_r\_regime})} For every arbitrarily small slope $\alpha > 0$, there exist $m \ge 1$ and $r \ge 1$ satisfying $r \le \alpha m$ (with $m = 2^k - 1$ and $r = \Theta(\log m)$) such that
  \[
    R_{m,r}(G) > C r \log_2(m+1) \qquad \text{for every } G \in (\F^{m \times m})^s.
  \]
\end{enumerate}
The Lean statements \code{disproof\_for\_dim\_ge\_three} and \code{disproof\_linear\_r\_regime} assert only the existence of such $m, r \ge 1$ (with $r \le \alpha m$ in~(ii)); the parenthetical specifications ($r = (s-1)m$, arbitrarily large $m = 2^k - 1$, $r = \Theta(\log m)$) are established in the prose proof below.
\end{corollary}

\begin{remark}[Consequence for Pan's Theorem~7 / Theorem~10 upgrade]\label{rem:thm7-consequence}
A natural question upon observing~\eqref{eq:full-lb} at $r = (s-1)m$ is whether~\eqref{eq:pan-target} fails only because $r$ is allowed to be large. Pan does not write out the argument behind~\cite[Remark~8]{Pan2026}, and neither~\cite[Theorem~7]{Pan2026} (stated for complete random designs) nor~\cite[Theorem~10]{Pan2026} involves a linear-$r$ regime. In our reading, adapting Pan's proof of~\cite[Theorem~2]{Pan2026} (the total-variation bound behind the $O(m^{-1/2})$ rate of~\cite[Theorem~7]{Pan2026}, whose union bound runs over $2 \le r \le \lfloor 2 c_s m \rfloor$) to random linear scrambling would invoke $R_{m,r} \le C r \log_2(m+1)$ only for $1 \le r \le \lfloor 2 c'_s m \rfloor$, where $c'_s = c'_s(s, C) > 0$ can be chosen arbitrarily small; this is our interpretation, not a statement made in~\cite{Pan2026}. A simpler identity-scrambler argument (bounding $\Prob(V)$ by the probability that all top-left $t_j \times t_j$ blocks of $M_j$ equal $I_{t_j}$) yields only $R_{m,r} \ge m r - \sum_{j=1}^s \binom{t_j}{2}$, which turns negative for $r = \lfloor \alpha m \rfloor$ and all sufficiently large $m$ whenever $\alpha < \alpha^*(s) := s - 1 - \sqrt{s(s-2)}$ (note $\alpha^*(s) \sim 1/(2s)$ as $s \to \infty$) and therefore leaves the small-slope regime open. By contrast, our column-rank bound~\eqref{eq:refined-lb} replaces $\binom{t_j}{2}$ with $f_r(t_j)$, capturing the linear-algebraic saturation of each column at dimension $r$. This produces the quadratic bound~\eqref{eq:quad-lb} down to $r \le m/(s-1)$, refuting~\eqref{eq:pan-target} already at $r = \Theta(\log m) \ll \alpha m$ for every $\alpha > 0$. Consequently, for all $s \ge 3$, the $O(m^{-1/2})$ rate of~\cite[Theorem~7]{Pan2026} cannot be transferred to random linear scrambling via the linear-in-$r$ rank-deficiency hypothesis of Remark~8, even when that hypothesis is only required for $1 \le r \le \alpha m$; this does not show that the rate itself fails for random linear scrambling. By contrast, Pan's proof of~\cite[Theorem~10]{Pan2026} uses the rank deficiency only for $r \le \tfrac34 \log_2 m$, and for $r \le c \log_2(m+1)$ the bound~\eqref{eq:quad-lb} is compatible with $R_{m,r} \le C r \log_2(m+1)$ as soon as $C \ge ((s-2)c + s)/2$. Whether, for $s \ge 3$, some generating matrices satisfy a linear-in-$r$ bound in such logarithmic ranges of $r$, and the true order of $\min_G R_{m,r}(G)$ for $s \ge 3$, are not settled here.
\end{remark}

In dimensions $s \in \{1, 2\}$, the situation is completely positive and exact. Let $J_m \in \GL_m(\F)$ denote the $m \times m$ anti-diagonal matrix with entries $(J_m)_{i,c} = \delta_{m-1-i, c}$ ($0 \le i, c < m$), so that $(I_m, J_m)$ is the classical $(0,m,2)$-net generating pair.

\begin{theorem}[Exact characterization and global optimality for $s \le 2$]\label{thm:dim12}
Under infinite-precision random linear scrambling:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(\code{exact\_rankDeficiency\_dim\_one})} For $s = 1$, every nonsingular $G_1 \in \GL_m(\F)$ satisfies $R_{m,r}(G_1) = 0$ for all $m \ge 1$ and $r \ge 0$.
  \item \textup{(\code{rankDeficiency\_ge\_min\_dim\_two}, \code{exact\_rankDeficiency\_dim\_two\_antidiag})} For $s = 2$, every pair $G = (G_1, G_2) \in (\F^{m \times m})^2$ (singular or nonsingular) satisfies
  \[
    R_{m,r}(G_1, G_2) \ge \min(r, m) \qquad \text{for all } m, r \ge 1,
  \]
  and equality holds identically for the anti-diagonal $(0,m,2)$-net pair:
  \[
    R_{m,r}(I_m, J_m) = \min(r, m) \qquad \text{for all } m, r \ge 1.
  \]
  In particular, $(I_m, J_m)$ is globally optimal simultaneously for all $m, r \ge 1$ and satisfies $R_{m,r}(I_m, J_m) \le r \le r \log_2(m+1)$ (constant $C = 1$, with no logarithmic factor).
\end{enumerate}
\end{theorem}

The remainder of the paper follows the structure of our Lean~4 formalization \code{Proof.lean} directly: Section~\ref{sec:model} establishes projective level-invariance, monotonicity in $r$, Pan's Case-1 high-bit inductive reduction, and the $s = 1$ theorem; Section~\ref{sec:lower} proves Theorem~\ref{thm:refined-lb} and Corollary~\ref{cor:disproof}; Section~\ref{sec:dim2} proves the block-peeling upper bound for $(I_m, J_m)$, Theorem~\ref{thm:dim12}(ii), and Theorem~\ref{thm:dichotomy}; Section~\ref{sec:lean} records the Lean~4 formalization, axiom and binder audit, and independent Python cross-validation.

\section{Infinite-Precision Semantics, Projective Invariance, and High-Bit Reduction}\label{sec:model}

To make the infinite-precision ($E = \infty$) model completely elementary and free of measure-theoretic subtleties, we formalize cylinder-event probabilities directly through finite projective levels $L \ge m$.

\subsection{Frequencies, Heights, and Finite-Level Scramblers}\label{subsec:freq-scramblers}
Let $\mathrm{Freq}_s := \{0,\dots,s-1\} \to (\Nzero \to_0 \F)$ be the $\F$-vector space of $s$-tuples of finitely supported binary bit-vectors. For $\boldsymbol{k} \in \mathrm{Freq}_s$, define its bit-height (matching $\max_j \lceil \kappa_j \rceil$ in~\cite{Pan2026}) by
\[
  \height(\boldsymbol{k}) := \max_{0 \le j < s} \max\{\ell + 1 : \boldsymbol{k}_{j,\ell} = 1\} \in \Nzero \qquad (\max \emptyset := 0),
\]
and for a finite set $V \subset \mathrm{Freq}_s$, define $\height(V) := \max_{\boldsymbol{k} \in V} \height(\boldsymbol{k})$.

A finite set $V \subset \mathrm{Freq}_s$ belongs to $\mathcal{V}_r$ if and only if every $\boldsymbol{k} \in V$ is nonzero, $|V| = r$, and $V$ is linearly independent over $\F$. Equivalently (\code{isValidFreqSet\_iff\_card\_and\_finrank}), $V \in \mathcal{V}_r$ if and only if $|V| = r$ and $\dim_{\F}\operatorname{span}_{\F}(V) = r$.

For integers $L \ge m$, let $\mathcal{L}_{L,m}$ denote the finite set of $L \times m$ matrices $M \in \F^{L \times m}$ satisfying $M_{i,c} = 1$ whenever $i = c$ and $M_{i,c} = 0$ whenever $i < c$ ($0 \le i < L$, $0 \le c < m$). Clearly $\mathcal{L}_{L,m}$ is in bijection with $\F^{\{(i,c) : 0 \le c < m,\; c < i < L\}}$, so $|\mathcal{L}_{L,m}| = 2^{m(m-1)/2 + (L-m)m} > 0$. For $G = (G_0, \dots, G_{s-1}) \in (\F^{m \times m})^s$ and $M = (M_0, \dots, M_{s-1}) \in \mathcal{L}_{L,m}^s$, define the $\F$-linear evaluation map
\[
  \mathrm{eval}_{G,M}(\boldsymbol{k}) := \sum_{j=0}^{s-1} (\boldsymbol{k}_{j,0}, \dots, \boldsymbol{k}_{j,L-1}) (M_j G_j) \in \F^m,
\]
and the level-$L$ survival probability
\[
  \Prob_L(V) := \frac{\#\bigl\{M \in \mathcal{L}_{L,m}^s : \mathrm{eval}_{G,M}(\boldsymbol{k}) = \mathbf{0} \text{ for all } \boldsymbol{k} \in V\bigr\}}{|\mathcal{L}_{L,m}|^s}.
\]

\begin{lemma}[Projective level-invariance and span invariance]\label{lem:proj-inv}
Let $G \in (\F^{m \times m})^s$ and $V \subset \mathrm{Freq}_s$ be finite.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(\code{survivalProbAt\_eq\_of\_le})} For all $m \le L_1 \le L_2$ with $\height(V) \le L_1$, we have $\Prob_{L_2}(V) = \Prob_{L_1}(V)$.
  \item Setting $\Prob(V) := \Prob_{\max(m,\height(V))}(V)$, we have $\Prob(V) = \Prob_L(V)$ for every $L \ge \max(m, \height(V))$.
  \item \textup{(\code{survivalProb\_eq\_of\_span\_eq})} If $\operatorname{span}_{\F}(V_1) = \operatorname{span}_{\F}(V_2)$, then $\Prob(V_1) = \Prob(V_2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), since $m \le L_1 \le L_2$, splitting off the bottom $L_2 - L_1$ rows of each $M_j \in \mathcal{L}_{L_2,m}$ gives a bijection $\mathcal{L}_{L_2,m}^s \xrightarrow{\sim} \mathcal{L}_{L_1,m}^s \times (\F^{(L_2-L_1) \times m})^s$. Because $\height(V) \le L_1$, every $\boldsymbol{k} \in V$ vanishes on all bit positions $\ell \ge L_1$, so $\mathrm{eval}_{G,M}(\boldsymbol{k})$ depends only on the restriction of $M$ to $\mathcal{L}_{L_1,m}^s$. The common factor $|\F^{(L_2-L_1)\times m}|^s$ cancels between numerator and denominator. Part~(ii) follows immediately from~(i) with $L_1 = \max(m, \height(V))$. For~(iii), at level $L = \max(m, \height(V_1), \height(V_2))$, the map $\boldsymbol{k} \mapsto \mathrm{eval}_{G,M}(\boldsymbol{k})$ is $\F$-linear, so $V_i \subset \ker(\mathrm{eval}_{G,M})$ holds if and only if $\operatorname{span}_{\F}(V_i) \subset \ker(\mathrm{eval}_{G,M})$.
\end{proof}

\begin{lemma}[Nonemptiness, boundedness, and multiplicative characterization]\label{lem:nonempty}
Let $s \ge 1$, $m, r \in \Nzero$, and $G \in (\F^{m \times m})^s$ (singular or nonsingular).
\begin{enumerate}[label=(\roman*)]
  \item \textup{(\code{exists\_valid\_pos\_survivalProb})} The set $V_0 := \{e_{0, m+i} : 0 \le i < r\}$, where $e_{0,\ell} \in \mathrm{Freq}_s$ has a single $1$ at coordinate $0$ and bit position $\ell$, satisfies $V_0 \in \mathcal{V}_r$ and $\Prob(V_0) > 0$.
  \item The set $\{\log_2 \Prob(V) : V \in \mathcal{V}_r,\, \Prob(V) > 0\}$ is nonempty and bounded above by $0$.
  \item \textup{(\code{rankDeficiency\_le\_int\_iff})} For every integer $B \in \Z$,
  \[
    R_{m,r}(G) \le B \iff \forall V \in \mathcal{V}_r,\quad \Prob(V) \le 2^{B - m r}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
The vectors $e_{0,m+i}$ ($0 \le i < r$) are clearly nonzero, distinct, and linearly independent, with $\height(V_0) \le m + r$. At level $L = m + r$, the scrambler tuple $M^{(0)} \in \mathcal{L}_{m+r,m}^s$ whose strictly lower-triangular entries (including all rows $i \ge m$) are identically $0$ satisfies $(M^{(0)}_0 G_0)_{m+i,:} = \mathbf{0}$ for every $0 \le i < r$, so $V_0$ survives at $M^{(0)}$ and $\Prob(V_0) = \Prob_{m+r}(V_0) \ge |\mathcal{L}_{m+r,m}|^{-s} > 0$. Since $\Prob(V) \le 1$, $\log_2 \Prob(V) \le 0$ whenever $\Prob(V) > 0$. Part~(iii) follows directly from monotonicity of $\log_2$ on $(0,\infty)$, the equivalence $\log_2 x \le z \iff x \le 2^z$ ($x > 0, z \in \Z$), and the trivial inequality $0 \le 2^{B - mr}$ when $\Prob(V) = 0$.
\end{proof}

\subsection{Monotonicity in \texorpdfstring{$r$}{r} and Pan's Case-1 High-Bit Reduction}\label{subsec:case1}

\begin{proposition}[Monotonicity in $r$; \code{rankDeficiency\_le\_succ}]\label{prop:mono}
For all $s \ge 1$, $m, r \in \Nzero$, and arbitrary $G \in (\F^{m \times m})^s$,
\[
  R_{m,r}(G) \le R_{m,r+1}(G).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:nonempty}, it suffices to show that for every $V \in \mathcal{V}_r$ with $\Prob(V) > 0$, there exists $V' \in \mathcal{V}_{r+1}$ with $\Prob(V') \ge 2^{-m}\Prob(V)$ (since then $m r + \log_2 \Prob(V) \le m(r+1) + \log_2 \Prob(V') \le R_{m,r+1}(G)$). Set $L := \max(m, \height(V))$ and $k^* := e_{0,L}$. Since every $\boldsymbol{k} \in V$ vanishes at bit $(0, L)$, we have $k^* \notin \operatorname{span}_{\F}(V)$, so $V' := V \cup \{k^*\} \in \mathcal{V}_{r+1}$ and $\height(V') \le L + 1$.

At level $L + 1$, decompose $M \in \mathcal{L}_{L+1,m}^s$ into the pair $(\mathrm{base}, v)$, where $v \in \F^m$ is row $L$ of $M_0$ (completely free since $L \ge m$) and $\mathrm{base}$ records all remaining entries of $M$. Since every $\boldsymbol{k} \in V$ has $\boldsymbol{k}_{0,L} = 0$, survival of $V$ is independent of $v$, so the number of scramblers at which $V$ survives is $|B| \cdot 2^m$, where $B$ is the set of $\mathrm{base}$ configurations for which $V$ survives. On the other hand, whenever $\mathrm{base} \in B$ and $v = \mathbf{0}$, row $L$ of $M_0 G_0$ is $\mathbf{0}$, so $k^*$ also survives alongside $V$. Hence $V'$ survives on at least $|B|$ scramblers at level $L + 1$, giving $\Prob(V') = \Prob_{L+1}(V') \ge 2^{-m} \Prob_{L+1}(V) = 2^{-m}\Prob(V)$.
\end{proof}

\begin{proposition}[Case-1 high-bit inductive reduction]\label{prop:case1}
Assume every $G_j \in \GL_m(\F)$ ($0 \le j < s$).
\begin{enumerate}[label=(\roman*)]
  \item \textup{(\code{survivalProb\_eq\_inv\_two\_pow\_mul\_of\_gt\_m})} For every $V \in \mathcal{V}_{r+1}$ with $\height(V) > m$, there exists $V_1 \in \mathcal{V}_r$ such that
  \[
    \Prob(V) = 2^{-m}\,\Prob(V_1).
  \]
  \item \textup{(\code{survivalProb\_le\_of\_truncated\_bound})} Let $B : \Nzero \to \Z$ be nondecreasing with $B(0) \ge 0$. If $\Prob(V) \le 2^{B(r) - m r}$ holds for every $r \ge 1$ and every truncated set $V \in \mathcal{V}_r$ with $\height(V) \le m$, then $\Prob(V) \le 2^{B(r) - m r}$ holds for every $r \ge 0$ and every $V \in \mathcal{V}_r$ (under full $E = \infty$ semantics).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), write $\height(V) = L + 1$ with $L \ge m$. Choose $\boldsymbol{k}_0 \in V$ and $j_0 \in \{0, \dots, s-1\}$ attaining the maximum height, so that $(\boldsymbol{k}_0)_{j_0, L} = 1$. Define the $\F$-linear elimination map on $V$:
\[
  \mathrm{elim}(\boldsymbol{k}) := \begin{cases} \boldsymbol{k}_0, & \boldsymbol{k} = \boldsymbol{k}_0, \\ \boldsymbol{k} \oplus \boldsymbol{k}_{j_0,L}\,\boldsymbol{k}_0, & \boldsymbol{k} \neq \boldsymbol{k}_0. \end{cases}
\]
Because $V$ is linearly independent, $\mathrm{elim}$ is injective on $V$, and $V' := \mathrm{elim}(V)$ satisfies $\operatorname{span}_{\F}(V') = \operatorname{span}_{\F}(V)$, $|V'| = r + 1$, and $\height(V') \le L + 1$. Set $V_1 := V' \setminus \{\boldsymbol{k}_0\} \in \mathcal{V}_r$; by construction, every $\boldsymbol{k} \in V_1$ has $\boldsymbol{k}_{j_0, L} = 0$.

At level $L + 1$, split $M \in \mathcal{L}_{L+1,m}^s$ into $(\mathrm{base}, v)$, where $v \in \F^m$ is row $L$ of $M_{j_0}$ (free since $L \ge m$). For any $\boldsymbol{k} \in \mathrm{Freq}_s$,
\[
  \mathrm{eval}_{G,(\mathrm{base},v)}(\boldsymbol{k}) = \boldsymbol{k}_{j_0,L}\,(v^{\mathsf{T}} G_{j_0}) + \mathrm{eval}_{G,(\mathrm{base},\mathbf{0})}(\boldsymbol{k}).
\]
Since every $\boldsymbol{k} \in V_1$ has $\boldsymbol{k}_{j_0,L} = 0$, $V_1$ survives at $(\mathrm{base}, v)$ if and only if $\mathrm{base} \in B$ (the set of $\mathrm{base}$ configurations where $V_1$ survives at $v = \mathbf{0}$), giving $|B| \cdot 2^m$ surviving scramblers for $V_1$. Meanwhile, $V' = V_1 \cup \{\boldsymbol{k}_0\}$ survives at $(\mathrm{base}, v)$ if and only if $\mathrm{base} \in B$ and
\[
  v^{\mathsf{T}} G_{j_0} = \mathrm{eval}_{G,(\mathrm{base},\mathbf{0})}(\boldsymbol{k}_0).
\]
Because $G_{j_0} \in \GL_m(\F)$ is invertible, for each $\mathrm{base} \in B$ there is a \emph{unique} solution $v_{\mathrm{sol}} \in \F^m$, namely $v_{\mathrm{sol}} = \mathrm{eval}_{G,(\mathrm{base},\mathbf{0})}(\boldsymbol{k}_0)\,G_{j_0}^{-1}$. Hence $V'$ survives on exactly $|B|$ scramblers at level $L + 1$, and by Lemma~\ref{lem:proj-inv}(iii),
\[
  \Prob(V) = \Prob(V') = \Prob_{L+1}(V') = 2^{-m}\,\Prob_{L+1}(V_1) = 2^{-m}\,\Prob(V_1).
\]

Part~(ii) follows by induction on $r$. For $r = 0$, $\Prob(V) \le 1 = 2^0 \le 2^{B(0)}$. For $r + 1$, if $\height(V) \le m$ the hypothesis applies directly; if $\height(V) > m$, part~(i) and the induction hypothesis give
\[
  \Prob(V) = 2^{-m}\Prob(V_1) \le 2^{-m} \cdot 2^{B(r) - mr} = 2^{B(r) - m(r+1)} \le 2^{B(r+1) - m(r+1)}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim12}(i) ($s = 1$)]
Let $G_0 \in \GL_m(\F)$. For any $r' \ge 1$ and any $W \in \mathcal{V}_{r'}$ with $\height(W) \le m$, pick any $\boldsymbol{k} \in W$; then $\boldsymbol{k} \neq \mathbf{0}$ has support inside $\{0, \dots, m-1\}$. For every $M_0 \in \mathcal{L}_{m,m}$, both $M_0$ (being unit lower-triangular) and $G_0$ are nonsingular, so $\mathrm{eval}_{G_0, M_0}(\boldsymbol{k}) = \vec{k}^{\mathsf{T}} M_0 G_0 \neq \mathbf{0}$. Hence $\Prob(W) = 0 \le 2^{0 - mr'}$. Applying Proposition~\ref{prop:case1}(ii) with $B \equiv 0$ and Lemma~\ref{lem:nonempty}(iii) gives $R_{m,r}(G_0) \le 0$. Conversely, at $r = 0$ the empty set $\emptyset \in \mathcal{V}_0$ has $\Prob(\emptyset) = 1$, so $R_{m,0}(G_0) = 0$, and Proposition~\ref{prop:mono} gives $R_{m,r}(G_0) \ge R_{m,0}(G_0) = 0$. Therefore $R_{m,r}(G_0) = 0$ for all $m \ge 1$ and $r \ge 0$.
\end{proof}

\section{Unified Refined Universal Lower Bound and Disproof for \texorpdfstring{$s \ge 3$}{s >= 3}}\label{sec:lower}

We now prove Theorem~\ref{thm:refined-lb} and Corollary~\ref{cor:disproof}. Throughout this section, no invertibility assumption on $G_0, \dots, G_{s-1} \in \F^{m \times m}$ is required.

\begin{lemma}[Closed forms for $f_r(t)$]\label{lem:fcap}
For $f_r(t) = \sum_{u=0}^{t-1} \min(r, u)$ (formalized in \code{two\_\allowbreak mul\_\allowbreak fCap\_\allowbreak of\_\allowbreak le} and \code{two\_\allowbreak mul\_\allowbreak fCap\_\allowbreak of\_\allowbreak ge}),
\[
  2 f_r(t) = \begin{cases} t(t-1), & \text{if } t \le r, \\ 2 r t - r(r+1), & \text{if } t \ge r. \end{cases}
\]
\end{lemma}

\begin{proof}
If $t \le r$, then $\min(r, u) = u$ for $0 \le u < t$, so $2 f_r(t) = 2 \sum_{u=0}^{t-1} u = t(t-1)$. If $t \ge r$, induction on $t \ge r$ starting from $2 f_r(r) = r(r-1) = 2 r^2 - r(r+1)$ adds $2 \min(r, t) = 2 r$ at each step $t \to t+1$, yielding $2 f_r(t) = 2 r t - r(r+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refined-lb}]
Fix $s, m, r \in \Nzero$, a truncation vector $t = (t_0, \dots, t_{s-1}) \in \Nzero^s$ with $t_j \le m$ and $\sum_{j=0}^{s-1} t_j = m + r$, and arbitrary $G_0, \dots, G_{s-1} \in \F^{m \times m}$.

\medskip\noindent
\textbf{Step 1 (Left-kernel witness).}
Let $\mathrm{DomW} := \prod_{j=0}^{s-1} \F^{t_j}$ and define the $\F$-linear map $\Phi : \mathrm{DomW} \to \F^m$ by stacking the top $t_j$ rows of each $G_j$:
\[
  \Phi(x)_{\mathrm{col}} := \sum_{j=0}^{s-1} \sum_{a=0}^{t_j - 1} x_{j,a}\,(G_j)_{a, \mathrm{col}} \qquad (0 \le \mathrm{col} < m).
\]
Since $\dim_{\F}(\mathrm{DomW}) = \sum_{j=0}^{s-1} t_j = m + r$ and $\dim_{\F}(\im \Phi) \le m$, rank-nullity gives $\dim_{\F}(\ker \Phi) \ge r$. Choose $r$ linearly independent vectors $w^{(0)}, \dots, w^{(r-1)} \in \ker \Phi$. Embedding each $w^{(i)}$ into $\mathrm{Freq}_s$ by padding bit positions $\ell \ge t_j$ with zeros defines $r$ linearly independent nonzero frequencies $\boldsymbol{k}^{(0)}, \dots, \boldsymbol{k}^{(r-1)} \in \mathrm{Freq}_s$. Thus $V := \{\boldsymbol{k}^{(0)}, \dots, \boldsymbol{k}^{(r-1)}\} \in \mathcal{V}_r$ and $\height(V) \le \max_j t_j \le m$.

\medskip\noindent
\textbf{Step 2 (Column-wise factorization of the scrambling map).}
For each $j \in \{0, \dots, s-1\}$, let $\mathcal{N}_{t_j} := \prod_{c=0}^{t_j - 1} \F^{\{a : c < a < t_j\}}$ denote the $\F$-vector space of strictly lower-triangular $t_j \times t_j$ binary blocks parameterized column-by-column. Because $t_j \le m$, splitting a square scrambler $M_j \in \mathcal{L}_{m,m}$ into its strictly lower-triangular entries with row index $a < t_j$ and its remaining free entries with row index $a \ge t_j$ yields a bijection
\[
  \mathcal{L}_{m,m}^s \xrightarrow{\;\sim\;} \mathrm{DomN} \times \mathrm{Rest}, \qquad \mathrm{DomN} := \prod_{j=0}^{s-1} \mathcal{N}_{t_j}.
\]
Write $N = \mathrm{proj}(M) \in \mathrm{DomN}$ for the projection of $M \in \mathcal{L}_{m,m}^s$. For each $j$ and each column $c \in \{0, \dots, t_j - 1\}$, define the column-wise $\F$-linear map
\[
  \mathrm{colMap}_{j,c} : \F^{\{a : c < a < t_j\}} \longrightarrow \F^r, \qquad
  (\mathrm{colMap}_{j,c}(v))_i := \sum_{a = c + 1}^{t_j - 1} w^{(i)}_{j,a}\, v_a.
\]
Set $\mathrm{Mid} := \prod_{j=0}^{s-1} \prod_{c=0}^{t_j - 1} \im(\mathrm{colMap}_{j,c})$, and define the $\F$-linear maps $A' : \mathrm{DomN} \to \mathrm{Mid}$ and $B_{\mathrm{inc}} : \mathrm{Mid} \to \F^{r \times m}$ by
\[
  A'(N)_{j,c} := \mathrm{colMap}_{j,c}(N_{j,c}), \qquad
  B_{\mathrm{inc}}(Y)_{i,\mathrm{col}} := \sum_{j=0}^{s-1} \sum_{c=0}^{t_j - 1} (Y_{j,c})_i\,(G_j)_{c,\mathrm{col}},
\]
and set $\Psi := B_{\mathrm{inc}} \circ A' : \mathrm{DomN} \to \F^{r \times m}$.

For every $M \in \mathcal{L}_{m,m}^s$, $0 \le i < r$, and $0 \le \mathrm{col} < m$, because $M_j$ is unit lower-triangular and $\boldsymbol{k}^{(i)}_{j,a} = 0$ for $a \ge t_j$, expanding $(M_j G_j)_{a,\mathrm{col}} = (G_j)_{a,\mathrm{col}} + \sum_{c < a} (N_j)_{a,c}(G_j)_{c,\mathrm{col}}$ yields
\begin{align*}
  \mathrm{eval}_{G,M}(\boldsymbol{k}^{(i)})_{\mathrm{col}}
  &= \underbrace{\sum_{j=0}^{s-1} \sum_{a=0}^{t_j-1} w^{(i)}_{j,a}\,(G_j)_{a,\mathrm{col}}}_{=\,\Phi(w^{(i)})_{\mathrm{col}}\,=\,0}
   + \sum_{j=0}^{s-1} \sum_{a=0}^{t_j-1} w^{(i)}_{j,a} \sum_{c=0}^{a-1} (N_j)_{a,c}\,(G_j)_{c,\mathrm{col}} \\
  &= \sum_{j=0}^{s-1} \sum_{c=0}^{t_j-1} \Biggl(\sum_{a=c+1}^{t_j-1} w^{(i)}_{j,a}\,(N_j)_{a,c}\Biggr) (G_j)_{c,\mathrm{col}}
   = \Psi(\mathrm{proj}(M))_{i,\mathrm{col}}.
\end{align*}
Thus $V$ survives at $M \in \mathcal{L}_{m,m}^s$ if and only if $\mathrm{proj}(M) \in \ker \Psi$.

\medskip\noindent
\textbf{Step 3 (Exact kernel probability and column-rank upper bound).}
By Lemma~\ref{lem:proj-inv}(ii) (at level $L = m$) and the bijection $\mathcal{L}_{m,m}^s \simeq \mathrm{DomN} \times \mathrm{Rest}$, the factor $|\mathrm{Rest}|$ cancels and rank-nullity on $\Psi$ yields
\[
  \Prob(V) = \Prob_m(V) = \frac{|\ker \Psi| \cdot |\mathrm{Rest}|}{|\mathrm{DomN}| \cdot |\mathrm{Rest}|}
  = \frac{2^{\dim_{\F}(\ker \Psi)}}{2^{\dim_{\F}(\mathrm{DomN})}}
  = 2^{-\dim_{\F}(\im \Psi)}.
\]
Because $\Psi = B_{\mathrm{inc}} \circ A'$ factors through $\mathrm{Mid}$, and for each $(j,c)$ the image $\im(\mathrm{colMap}_{j,c})$ lies in $\F^r$ while its domain has dimension $t_j - 1 - c$, we obtain
\begin{align*}
  \dim_{\F}(\im \Psi)
  &\le \dim_{\F}(\mathrm{Mid})
   = \sum_{j=0}^{s-1} \sum_{c=0}^{t_j - 1} \dim_{\F}\bigl(\im(\mathrm{colMap}_{j,c})\bigr) \\
  &\le \sum_{j=0}^{s-1} \sum_{c=0}^{t_j - 1} \min(r, t_j - 1 - c)
   = \sum_{j=0}^{s-1} \sum_{u=0}^{t_j - 1} \min(r, u)
   = \sum_{j=0}^{s-1} f_r(t_j).
\end{align*}
Therefore $\Prob(V) \ge 2^{-\sum_{j=0}^{s-1} f_r(t_j)} > 0$, whence
\[
  R_{m,r}(G) \ge m r + \log_2 \Prob(V) \ge m r - \sum_{j=0}^{s-1} f_r(t_j),
\]
proving~\eqref{eq:refined-lb}.

\medskip\noindent
\textbf{Deduction of (i) and (ii).}
Suppose $s \ge 2$.
\begin{itemize}
  \item For~(i), assume $r \ge 1$ and $(s-1)r \le m$. Set $t_0 := m - (s-2)r$ and $t_j := r$ for $1 \le j \le s - 1$. Then $r \le t_0 \le m$, $t_j \le m$, and $\sum_{j=0}^{s-1} t_j = m - (s-2)r + (s-1)r = m + r$. By Lemma~\ref{lem:fcap},
  \begin{align*}
    2 \sum_{j=0}^{s-1} f_r(t_j)
    &= \bigl(2 r t_0 - r(r+1)\bigr) + (s-1) r(r-1) \\
    &= 2 r m - 2(s-2)r^2 - r^2 - r + (s-1)r^2 - (s-1)r \\
    &= 2 m r - (s-2) r^2 - s r.
  \end{align*}
  Substituting into~\eqref{eq:refined-lb} yields $R_{m,r}(G) \ge ((s-2)r^2 + s r)/2$. (Note that the balanced truncation $t_j = \lfloor (m+r+j)/s \rfloor$ satisfies $t_j \ge r$ for all $j$ under $(s-1)r \le m$ and gives the exact same value.)
  \item For~(ii), take $r = (s-1)m$ and $t_j := m$ for all $0 \le j < s$. Then $\sum_{j=0}^{s-1} t_j = s m = m + r$ and $m \le r$, so Lemma~\ref{lem:fcap} gives $2\sum_{j=0}^{s-1} f_r(m) = s m(m-1)$ and therefore
  \[
    2 m r - 2 \sum_{j=0}^{s-1} f_r(m) = 2(s-1)m^2 - s m^2 + s m = (s-2) m^2 + s m,
  \]
  giving~\eqref{eq:full-lb}. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:disproof}]
First observe by induction that $k^2 \le 2^k$ for all integers $k \ge 4$: the base $k = 4$ is $16 \le 16$, and for $n \ge 4$ we have $2n + 1 \le n^2$, so $(n+1)^2 = n^2 + (2n+1) \le 2 n^2 \le 2^{n+1}$. Let $s \ge 3$ and $C \in \R$.

\medskip\noindent
\textbf{Part~(i).}
Choose $k_0 \in \N$ with $k_0 > 2(s-1)C / (s-2)$ and set $k := \max(4, k_0)$, $m := 2^k - 1 \ge 15$, and $r := (s-1)m \ge 1$. Then $\log_2(m+1) = k$ and $2(s-1)C < (s-2)k$, whence
\[
  2(s-1)C k < (s-2) k^2 \le (s-2) 2^k = (s-2)(m+1) = (s-2)m + (s-2) < (s-2)m + s.
\]
Multiplying by $m/2 > 0$ and applying Theorem~\ref{thm:refined-lb}(ii) yields, for every $G \in (\F^{m \times m})^s$,
\[
  C r \log_2(m+1) = C (s-1) m k < \frac{(s-2) m^2 + s m}{2} \le R_{m,r}(G).
\]
(Note that taking $k$ arbitrarily large produces arbitrarily large $m = 2^k - 1$.)

\medskip\noindent
\textbf{Part~(ii).}
Given $\alpha > 0$, pick $N_0 \in \N$ with $N_0 > 2C / (s-2)$ and set $N := \max(1, N_0)$, so that $2C < (s-2)N$. Next pick $k_1 \in \N$ with $k_1 > (N + \alpha)/\alpha$, set $k := \max(4, (s-1)N + 1, k_1)$, $m := 2^k - 1 \ge 15$, and $r := N k \ge 1$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $(s-1)r + 1 < (s-1) N k + k = ((s-1)N + 1) k \le k^2 \le 2^k = m + 1$, so $(s-1)r \le m$;
  \item $r + \alpha = N k + \alpha \le N k + \alpha k = (N + \alpha) k \le \alpha k^2 \le \alpha 2^k = \alpha(m+1)$, so $r \le \alpha m$;
  \item $\log_2(m+1) = k$, and $2 C r k < (s-2) N r k = (s-2) r^2 < (s-2) r^2 + s r$.
\end{enumerate}
By Theorem~\ref{thm:refined-lb}(i), for every $G \in (\F^{m \times m})^s$,
\[
  C r \log_2(m+1) = C r k < \frac{(s-2) r^2 + s r}{2} \le R_{m,r}(G). \qedhere
\]
\end{proof}

\section{Exact Optimality in Dimension \texorpdfstring{$s = 2$}{s = 2} via Block-Peeling Induction}\label{sec:dim2}

We now complete Theorem~\ref{thm:dim12}(ii) and Theorem~\ref{thm:dichotomy}. First, the universal lower bound for $s = 2$ is an immediate consequence of Theorem~\ref{thm:refined-lb}(i) and Proposition~\ref{prop:mono}:

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:dim12}(ii) (\code{rankDeficiency\_ge\_min\_dim\_two})]
Let $s = 2$, $m, r \ge 1$, and $G = (G_1, G_2) \in (\F^{m \times m})^2$. If $r \le m$, then $(s-1)r = r \le m$, so Theorem~\ref{thm:refined-lb}(i) gives $R_{m,r}(G) \ge (0 \cdot r^2 + 2r)/2 = r = \min(r, m)$. If $r > m$, applying Theorem~\ref{thm:refined-lb}(i) at $r = m$ and monotonicity (Proposition~\ref{prop:mono}) yields $R_{m,r}(G) \ge R_{m,m}(G) \ge m = \min(r, m)$.
\end{proof}

To prove the matching upper bound $R_{m,r}(I_m, J_m) \le \min(r, m)$ under exact $E = \infty$ semantics, recall that $J_m \in \GL_m(\F)$ satisfies $(J_m)_{i,c} = \delta_{m-1-i, c}$ and $J_m^2 = I_m$. Let $\mathcal{U}_m$ denote the set of unit upper-triangular $m \times m$ matrices over $\F$ ($U_{i,i} = 1$, $U_{i,c} = 0$ for $c < i$). Conjugation $L \mapsto J_m L J_m$ defines a bijection $\mathcal{L}_{m,m} \xrightarrow{\sim} \mathcal{U}_m$ (\code{unitLowerEquivUpper}), and $|\mathcal{L}_{m,m} \times \mathcal{U}_m| = 2^{m(m-1)}$.

We say that a matrix $W \in \F^{r \times m}$ is \emph{row-injective} (\code{RowInj}) if the map $z \mapsto z^{\mathsf{T}} W$ from $\F^r$ to $\F^m$ is injective (equivalently, $\rank_{\F}(W) = r$, which implies $r \le m$).

\begin{lemma}[Affine fiber cardinality; \code{card\_mulVec\_eq\_of\_rowInj}]\label{lem:fiber}
If $W \in \F^{r \times m}$ is row-injective, then the linear map $u \mapsto W u$ from $\F^m$ to $\F^r$ is surjective, and for every $y \in \F^r$,
\[
  \#\{u \in \F^m : W u = y\} = 2^{m - r}.
\]
\end{lemma}

\begin{proof}
Let $R := \im(u \mapsto W u) \subset \F^r$. If $d := \dim_{\F}(R) < r$, then choosing a basis $b_1, \dots, b_d$ of $R$, the evaluation map $z \mapsto (z^{\mathsf{T}} b_1, \dots, z^{\mathsf{T}} b_d)$ from $\F^r$ to $\F^d$ has a nonzero kernel vector $z \neq \mathbf{0}$, which satisfies $z^{\mathsf{T}} W u = 0$ for all $u \in \F^m$, hence $z^{\mathsf{T}} W = \mathbf{0}$, contradicting row-injectivity. Thus $R = \F^r$, so every fiber $\{u : W u = y\}$ is a coset of $\ker(u \mapsto W u)$, which has dimension $m - r$ by rank-nullity and therefore cardinality $2^{m-r}$.
\end{proof}

\begin{theorem}[Block-peeling solution count; \code{card\_lu\_solutions\_le}]\label{thm:lu-count}
For every integer $m \ge 1$, every $r \ge 0$, and every pair of matrices $K_1, W \in \F^{r \times m}$ with $W$ row-injective,
\begin{equation}\label{eq:lu-count}
  \#\bigl\{(L, U) \in \mathcal{L}_{m,m} \times \mathcal{U}_m : K_1 L = W U\bigr\} \le 2^{(m - r)(m - 1)}.
\end{equation}
\end{theorem}

\begin{proof}
We proceed by induction on $m \ge 1$.

\medskip\noindent
\textbf{Base case ($m = 1$).}
Since $|\mathcal{L}_{1,1} \times \mathcal{U}_1| = 1$, the left-hand side of~\eqref{eq:lu-count} is at most $1 = 2^{(1-r)\cdot 0}$.

\medskip\noindent
\textbf{Induction step ($m \to m + 1$).}
Assume~\eqref{eq:lu-count} holds at size $m \ge 1$, and let $K_1, W \in \F^{r \times (m+1)}$ with $W$ row-injective. If the solution set $\mathcal{S} := \{(L, U) \in \mathcal{L}_{m+1,m+1} \times \mathcal{U}_{m+1} : K_1 L = W U\}$ is empty, then $|\mathcal{S}| = 0 \le 2^{(m+1-r)m}$. Otherwise fix one solution $(L_0, U_0) \in \mathcal{S}$.

Peel off the last row of $L$ and the last column of $U$ (\code{unitLowerSnoc}, \code{unitUpperSnoc}):
\[
  L = \begin{pmatrix} L' & \mathbf{0} \\ \ell^{\mathsf{T}} & 1 \end{pmatrix}, \qquad
  U = \begin{pmatrix} U' & u \\ \mathbf{0}^{\mathsf{T}} & 1 \end{pmatrix}, \qquad
  K_1 = \begin{pmatrix} K_1' & c_1 \end{pmatrix}, \qquad
  W = \begin{pmatrix} W' & c_2 \end{pmatrix},
\]
where $L' \in \mathcal{L}_{m,m}$, $U' \in \mathcal{U}_m$, $\ell, u \in \F^m$, $K_1', W' \in \F^{r \times m}$, and $c_1, c_2 \in \F^r$. The matrix equation $K_1 L = W U$ over $\F$ splits cleanly into its last column and its first $m$ columns:
\begin{align}
  c_1 &= W' u + c_2, \label{eq:peel-last} \\
  K_1' L' + c_1 \ell^{\mathsf{T}} &= W' U'. \label{eq:peel-first}
\end{align}
We distinguish two cases depending on whether $c_1 = \mathbf{0}$.

\medskip\noindent
\emph{Case 1: $c_1 = \mathbf{0}$.}
Applying~\eqref{eq:peel-last} to $(L_0, U_0)$ yields $W' u_0 = c_2$. We claim $W'$ is row-injective: if $z^{\mathsf{T}} W' = \mathbf{0}$, then $z^{\mathsf{T}} c_2 = (z^{\mathsf{T}} W') u_0 = 0$, so $z^{\mathsf{T}} W = (z^{\mathsf{T}} W',\, z^{\mathsf{T}} c_2) = \mathbf{0}$, forcing $z = \mathbf{0}$ by row-injectivity of $W$. In particular, $r \le m$.

Since $c_1 = \mathbf{0}$, equations~\eqref{eq:peel-last}--\eqref{eq:peel-first} reduce to $W' u = c_2$ and $K_1' L' = W' U'$. Therefore the map $(L, U) \mapsto ((L', U'), u, \ell)$ injects $\mathcal{S}$ into
\[
  \bigl\{(L', U') \in \mathcal{L}_{m,m} \times \mathcal{U}_m : K_1' L' = W' U'\bigr\}
  \times \{u \in \F^m : W' u = c_2\}
  \times \F^m.
\]
By the induction hypothesis (for $K_1', W'$) and Lemma~\ref{lem:fiber},
\[
  |\mathcal{S}| \le 2^{(m-r)(m-1)} \cdot 2^{m-r} \cdot 2^m = 2^{(m-r)m + m} = 2^{(m + 1 - r)m}.
\]

\medskip\noindent
\emph{Case 2: $c_1 \neq \mathbf{0}$.}
Pick an index $i_0$ with $(c_1)_{i_0} = 1$, and write $r = r' + 1$ with $r' \ge 0$. Perform the invertible row operation adding row $i_0$ to every row $i \neq i_0$ having $(c_1)_i = 1$, replacing $(K_1, W)$ by $(K_1^{\mathrm{new}}, W^{\mathrm{new}})$. Because left multiplication by an invertible matrix over $\F$ preserves both the equation $K_1 L = W U$ and row-injectivity of $W$, we have $K_1^{\mathrm{new}} L = W^{\mathrm{new}} U$ for all $(L, U) \in \mathcal{S}$, $W^{\mathrm{new}}$ is row-injective, and the last column of $K_1^{\mathrm{new}}$ has entry $1$ in row $i_0$ and $0$ in every row $i \neq i_0$.

Let $\widetilde{K}, \widetilde{W} \in \F^{r' \times m}$ and $\widetilde{c}_2 \in \F^{r'}$ be obtained from $K_1^{\mathrm{new}}$ and $W^{\mathrm{new}}$ by deleting row $i_0$ (and separating the first $m$ columns from the last column). On the $r'$ rows $i \neq i_0$, equation~\eqref{eq:peel-last} for $(L_0, U_0)$ reads $\widetilde{W} u_0 = \widetilde{c}_2$. Hence $\widetilde{W}$ is row-injective: if $z^{\mathsf{T}} \widetilde{W} = \mathbf{0}$ for $z \in \F^{r'}$, then $z^{\mathsf{T}} \widetilde{c}_2 = (z^{\mathsf{T}} \widetilde{W}) u_0 = 0$, so extending $z$ by $0$ at row $i_0$ produces a vector $z_{\mathrm{ext}} \in \F^{r'+1}$ satisfying $z_{\mathrm{ext}}^{\mathsf{T}} W^{\mathrm{new}} = \mathbf{0}$, forcing $z_{\mathrm{ext}} = \mathbf{0}$ and $z = \mathbf{0}$. In particular, $r' \le m$.

Now, for any $(L, U) \in \mathcal{S}$, restricting~\eqref{eq:peel-last}--\eqref{eq:peel-first} to rows $i \neq i_0$ gives $\widetilde{W} u = \widetilde{c}_2$ and $\widetilde{K} L' = \widetilde{W} U'$. Crucially, restricting~\eqref{eq:peel-first} to row $i_0$ (where the last entry of $K_1^{\mathrm{new}}$ is $1$) yields
\[
  (K_1^{\mathrm{new}})_{i_0, 0:m-1}\, L' + \ell^{\mathsf{T}} = (W^{\mathrm{new}})_{i_0, 0:m-1}\, U',
\]
which \emph{uniquely determines} $\ell \in \F^m$ as a function of $(L', U')$! Consequently, the map $(L, U) \mapsto ((L', U'), u)$ is \emph{injective} from $\mathcal{S}$ into
\[
  \bigl\{(L', U') \in \mathcal{L}_{m,m} \times \mathcal{U}_m : \widetilde{K} L' = \widetilde{W} U'\bigr\}
  \times \{u \in \F^m : \widetilde{W} u = \widetilde{c}_2\}.
\]
Applying the induction hypothesis (for $\widetilde{K}, \widetilde{W}$) and Lemma~\ref{lem:fiber} yields
\[
  |\mathcal{S}| \le 2^{(m-r')(m-1)} \cdot 2^{m-r'} = 2^{(m-r')m} = 2^{((m+1) - (r'+1))m}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim12}(ii) (upper bound) and Theorem~\ref{thm:dichotomy}]
For the pair $G = (I_m, J_m)$, both matrices lie in $\GL_m(\F)$. By Lemma~\ref{lem:nonempty}(iii) and Proposition~\ref{prop:case1}(ii) with $B(r) := \min(r, m)$, to prove $R_{m,r}(I_m, J_m) \le \min(r, m)$ it suffices to show $\Prob(V) \le 2^{\min(r', m) - m r'}$ for every $r' \ge 1$ and every truncated set $V \in \mathcal{V}_{r'}$ with $\height(V) \le m$.

Enumerate $V = \{\boldsymbol{k}^{(0)}, \dots, \boldsymbol{k}^{(r'-1)}\}$, form the $r' \times m$ binary matrices $(K_1)_{i,l} := \boldsymbol{k}^{(i)}_{0,l}$ and $(K_2)_{i,l} := \boldsymbol{k}^{(i)}_{1,l}$, and set $W := K_2 J_m \in \F^{r' \times m}$. Under the bijection $(M_0, M_1) \mapsto (L, U) := (M_0, J_m M_1 J_m)$ from $\mathcal{L}_{m,m}^2$ onto $\mathcal{L}_{m,m} \times \mathcal{U}_m$, the survival condition $K_1 M_0 I_m + K_2 M_1 J_m = 0 \pmod{2}$ is equivalent to
\[
  K_1 L = K_2 M_1 J_m = (K_2 J_m)(J_m M_1 J_m) = W U.
\]
If no solution $(L_0, U_0)$ exists, then $\Prob(V) = 0 \le 2^{\min(r',m) - mr'}$. If a solution $(L_0, U_0)$ exists, then $W$ must be row-injective: indeed, if $z^{\mathsf{T}} W = \mathbf{0}$, then $z^{\mathsf{T}} K_2 = (z^{\mathsf{T}} W) J_m = \mathbf{0}$ and $(z^{\mathsf{T}} K_1) L_0 = z^{\mathsf{T}} W U_0 = \mathbf{0}$, which forces $z^{\mathsf{T}} K_1 = \mathbf{0}$ because $L_0 \in \mathcal{L}_{m,m}$ is nonsingular; since $\height(V) \le m$, this implies $\sum_{i=0}^{r'-1} z_i \boldsymbol{k}^{(i)} = \mathbf{0}$, hence $z = \mathbf{0}$ by linear independence of $V$. In particular, $r' \le m$, so $\min(r', m) = r'$. Theorem~\ref{thm:lu-count} therefore gives
\[
  \Prob(V) = \Prob_m(V)
  = \frac{\#\{(L, U) \in \mathcal{L}_{m,m} \times \mathcal{U}_m : K_1 L = W U\}}{2^{m(m-1)}}
  \le \frac{2^{(m - r')(m - 1)}}{2^{m(m-1)}}
  = 2^{r' - m r'}
  = 2^{\min(r', m) - m r'}.
\]
Combining with the universal lower bound $R_{m,r}(G) \ge \min(r, m)$ proves $R_{m,r}(I_m, J_m) = \min(r, m)$ for all $m, r \ge 1$, establishing Theorem~\ref{thm:dim12}(ii).

Finally, Theorem~\ref{thm:dichotomy} follows directly: (a)$\implies$(b) is immediate; (b)$\implies$(c) holds by Corollary~\ref{cor:disproof}(i) (if $s \ge 3$, no $C > 0$ can bound $R_{m,r}$ for all $m, r \ge 1$); and (c)$\implies$(a) holds with $C = 1$ using $G_1 = I_m$ for $s = 1$ (giving $0 \le r \log_2(m+1)$ since $\log_2(m+1) \ge \log_2 2 = 1$ for $m \ge 1$) and $(I_m, J_m)$ for $s = 2$ (giving $\min(r, m) \le r \le r \log_2(m+1)$).
\end{proof}

\section{Lean 4 Formalization, Audit Summary, and Cross-Validation}\label{sec:lean}

Every definition, numbered lemma, proposition, theorem, and corollary in Sections~\ref{sec:intro}--\ref{sec:dim2} has been formalized from scratch in Lean~4 (\code{Proof.lean}, 3,346 lines, 166,580 bytes, SHA-256 \hashcode{c66a1732cbe38c49624022f5a41bde83f1fc27c6e31e33012e734d7b1e40a4d7}) under namespace \code{SolveAll.LinearScramblingRankDeficiency}, using Lean~4.27.0 (commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}) and Mathlib~v4.27.0 (commit \hashcode{a3a10db0e9d66acbebf76c5e6a135066525ac900}) with \code{set\_option autoImplicit false} and \code{set\_option relaxedAutoImplicit false}; for Corollary~\ref{cor:disproof} only the existence statements are formalized (see the note after it).

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts used in Section~\ref{subsec:python}, at \companionrepo. The formalization covers square generating matrices $G_j \in \F^{m \times m}$ and $E = \infty$ only. Remarks~\ref{rem:conventions} and~\ref{rem:thm7-consequence}, the identification of $(I_m, J_m)$ as a $(0,m,2)$-net, the parenthetical specifications in Corollary~\ref{cor:disproof}, and the numerical checks of Section~\ref{subsec:python} are not formalized.

\subsection{Formalization Architecture and Semantic Safeguards}\label{subsec:lean-arch}
Two subtle formalization pitfalls are handled explicitly in \code{Proof.lean}:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Self-contained Dedekind-cut base-$2$ logarithm.} To keep imports minimal and self-contained over the host Mathlib snapshot, \code{log2} is defined on $(0, \infty)$ as the supremum of rationals $p/q$ with $2^p \le x^q$ (and $0$ on $x \le 0$), and certified via \code{log2\_mono}, \code{log2\_mul}, \code{log2\_two}, and the uniqueness theorem \code{log2\_unique}: any monotone homomorphism $(\R_{>0}, \cdot) \to (\R, +)$ sending $2 \mapsto 1$ agrees identically with \code{log2} on $(0, \infty)$.
  \item \textbf{Faithful encoding of $\log_2 0 = -\infty$.} In Mathlib, \code{Real.logb 2 0 = 0}, which would spuriously inflate a naive real-valued supremum over all $V \in \mathcal{V}_r$ to $m r$ whenever $\Prob(V) = 0$ (for example at $s = 1$). \code{rankDeficiency} avoids this junk-value hazard by taking the supremum over $\{V \in \mathcal{V}_r : 0 < \mathrm{survivalProb}\;G\;V\}$, which \code{exists\_valid\_pos\_survivalProb} proves is nonempty for every $s \ge 1, m, r$, and $G$, and \code{rankDeficiency\_le\_int\_iff} proves equivalent to the multiplicative bound $\forall V \in \mathcal{V}_r,\, \Prob(V) \le 2^{B - mr}$.
\end{enumerate}

The five primary exported theorem statements in \code{SolveAll.LinearScramblingRankDeficiency} are:
{\small
\begin{verbatim}
theorem sharp_dichotomy (s : Nat) (hs : 1 <= s) :
    (exists C > 0, forall m : Nat, 1 <= m ->
      exists G : Fin s -> Matrix (Fin m) (Fin m) (ZMod 2),
        (forall j, IsUnit (G j).det) /\
        forall r : Nat, 1 <= r ->
          rankDeficiency G r <= C * (r : Real) * log2 ((m : Real) + 1))
    <-> s <= 2

theorem sharp_dichotomy_arbitrary (s : Nat) (hs : 1 <= s) :
    (exists C > 0, forall m : Nat, 1 <= m ->
      exists G : Fin s -> Matrix (Fin m) (Fin m) (ZMod 2),
        forall r : Nat, 1 <= r ->
          rankDeficiency G r <= C * (r : Real) * log2 ((m : Real) + 1))
    <-> s <= 2

theorem not_exists_uniform_linear_bound :
    Not (forall s : Nat, 1 <= s -> exists C > 0, forall m : Nat, 1 <= m ->
      exists G : Fin s -> Matrix (Fin m) (Fin m) (ZMod 2),
        forall r : Nat, 1 <= r ->
          rankDeficiency G r <= C * (r : Real) * log2 ((m : Real) + 1))

theorem disproof_for_dim_ge_three (s : Nat) (hs : 3 <= s) (C : Real) :
    exists m : Nat, 1 <= m /\ exists r : Nat, 1 <= r /\
      forall G : Fin s -> Matrix (Fin m) (Fin m) (ZMod 2),
        C * (r : Real) * log2 ((m : Real) + 1) < rankDeficiency G r

theorem disproof_linear_r_regime (s : Nat) (hs : 3 <= s)
    (alpha : Real) (halpha : 0 < alpha) (C : Real) :
    exists m : Nat, 1 <= m /\ exists r : Nat, 1 <= r /\
      (r : Real) <= alpha * (m : Real) /\
      forall G : Fin s -> Matrix (Fin m) (Fin m) (ZMod 2),
        C * (r : Real) * log2 ((m : Real) + 1) < rankDeficiency G r
\end{verbatim}
}

\subsection{Kernel, Axiom, and Statement-Fidelity Audit}\label{subsec:audit}
The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script (run of 5~December~2026: exit code~$0$, no \code{sorry} warning, no static or axiom issues) and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration. A second automated check, run by a separate AI agent and also not reproduced in this document, re-ran the build script on 20 declarations, scanned the source for escape hatches, and compiled an exact-type harness. Both checks reported zero \code{sorry}, zero \code{admit}, zero \code{native\_decide}, zero custom axioms, and zero excess binders. Table~\ref{tab:lean-audit} summarizes the 14 declarations whose axioms were printed in the first check.

\begin{table}[ht!]
\centering
\caption{Kernel-audited declarations in \code{SolveAll.LinearScramblingRankDeficiency} (author's local check, Lean~4.27.0). All 14 declarations depend strictly on the three standard axioms \code{[propext, Classical.choice, Quot.sound]}.}\label{tab:lean-audit}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Lean declaration & Paper reference & Axioms (\code{\#print axioms}) \\
\midrule
\code{sharp\_dichotomy} & Thm.~\ref{thm:dichotomy} ((a)$\Leftrightarrow$(c)) & \code{propext, Classical.choice, Quot.sound} \\
\code{sharp\_dichotomy\_arbitrary} & Thm.~\ref{thm:dichotomy} ((b)$\Leftrightarrow$(c)) & \code{propext, Classical.choice, Quot.sound} \\
\code{not\_exists\_uniform\_linear\_bound} & Thm.~\ref{thm:dichotomy} (negation) & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_for\_dim\_ge\_three} & Cor.~\ref{cor:disproof}(i) & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_linear\_r\_regime} & Cor.~\ref{cor:disproof}(ii) & \code{propext, Classical.choice, Quot.sound} \\
\code{rankDeficiency\_ge\_refined} & Thm.~\ref{thm:refined-lb}, eq.~\eqref{eq:refined-lb} & \code{propext, Classical.choice, Quot.sound} \\
\code{rankDeficiency\_ge\_quadratic} & Thm.~\ref{thm:refined-lb}(i), eq.~\eqref{eq:quad-lb} & \code{propext, Classical.choice, Quot.sound} \\
\code{rankDeficiency\_ge\_full\_m} & Thm.~\ref{thm:refined-lb}(ii), eq.~\eqref{eq:full-lb} & \code{propext, Classical.choice, Quot.sound} \\
\code{exact\_rankDeficiency\_dim\_one} & Thm.~\ref{thm:dim12}(i) & \code{propext, Classical.choice, Quot.sound} \\
\code{exact\_rankDeficiency\_dim\_two\_antidiag} & Thm.~\ref{thm:dim12}(ii) (exact) & \code{propext, Classical.choice, Quot.sound} \\
\code{rankDeficiency\_ge\_min\_dim\_two} & Thm.~\ref{thm:dim12}(ii) (lower) & \code{propext, Classical.choice, Quot.sound} \\
\code{log2\_unique} & Sec.~\ref{subsec:lean-arch} & \code{propext, Classical.choice, Quot.sound} \\
\code{isValidFreqSet\_iff\_card\_and\_finrank} & Sec.~\ref{subsec:freq-scramblers} & \code{propext, Classical.choice, Quot.sound} \\
\code{survivalProbAt\_eq\_of\_le} & Lem.~\ref{lem:proj-inv}(i) & \code{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent Python Cross-Validation and Quantitative Thresholds}\label{subsec:python}
Two Python scripts (\code{explore.py} and \code{scout.py}, available at \companionrepo) are provided for reproducibility and numerical exploration; they play \emph{no} logical role in the mathematical proofs or Lean kernel verification. Running \code{explore.py} independently checks:
\begin{itemize}
  \item \textbf{Direct finite-$E$ ($E > m$) enumerations} (with $E \times m$ scramblers; $R_{m,r}^{[E]}$ denotes~\eqref{eq:Rmr-def} with the supremum restricted to frequencies supported on bit positions below $E$): confirms $R_{m,r}^{[E]}(I_m, J_m) = \min(r, m)$ for $r = 1,\dots,4$ at $(m, E) = (1, 4)$ and $(m, E) = (2, 3)$, as well as $R_{m,r}^{[E]} = 0$ for nonsingular $s = 1$ matrices ($r \le E - m$) versus $R_{2,r}^{[4]} = r$ ($r \le 3$) for a rank-$1$ singular $2 \times 2$ matrix.
  \item \textbf{Exhaustive $s = 2$ optimality checks:} enumerating all matrices in $\GL_1(\F)$ ($1$ matrix), $\GL_2(\F)$ ($6$ matrices), and $\GL_3(\F)$ ($168$ matrices) paired with $I_m$, plus all $256$ pairs (including singular matrices) in $\F^{2 \times 2}$, confirms $R_{m,r} \ge r$ ($1 \le r \le m$) everywhere; empirically for $m \in \{1, 2, 3\}$, the pairs $(I_m, G_2)$ attaining $R_{m,r} = r$ for all $1 \le r \le m$ are precisely the $2^{m(m-1)}$ matrices ($1$, $4$, and $64$, respectively) forming $(0,m,2)$-nets, coinciding with the double coset $\mathcal{L}_{m,m} J_m \mathcal{L}_{m,m}$.
  \item \textbf{Exact $\F$-rank oracle and small-$s$ tightness:} cross-checks the $\F$-linear survival probability $2^{-\rank(\Psi)}$ against brute-force scrambler enumeration across $57$ random and singular $(s, m, r)$ instances with $100\%$ exact agreement; exhaustively verifies all $36$ triples $(I_2, G_2, G_3) \in \GL_2(\F)^2$ for $s = 3, m = 2$ (minimum exact values $R_{2,r} = 2, 3, 4, 5$ matching $L_{\mathrm{new}} = 2, 3, 4, 5$ identically) and sampled triples for $(s, m) \in \{(3,3), (4,2), (5,2)\}$. In \code{scout.py}, exact enumeration over all $2^{18} = 262{,}144$ scrambler triples at $s = 3, m = 4, r = 8$ shows, for two of the three generator triples tested, that the supremum in~\eqref{eq:Rmr-def} restricted to frequency sets of bit-height at most $m$ equals the lower bound $14 = (4^2 + 12)/2$ of~\eqref{eq:full-lb}.
\end{itemize}

Table~\ref{tab:thresholds} illustrates the concrete counterexample thresholds yielded by Theorem~\ref{thm:refined-lb}, contrasting the refined bound $L_{\mathrm{new}}(s,m,r) := m r - \sum_j f_r(t_j)$ against the naive identity-scrambler bound $L_{\mathrm{old}}(s,m,r) := m r - \sum_j \binom{t_j}{2}$ (with balanced $t_j = \lfloor (m+r+j)/s \rfloor$) inside the small-slope regime $\alpha < \alpha^*(s) := s - 1 - \sqrt{s(s-2)}$.

\begin{table}[ht!]
\centering
\caption{Selected minimal parameters $(m, r)$ where Theorem~\ref{thm:refined-lb} universally refutes $R_{m,r}(G) \le C r \log_2(m+1)$ for all $G \in (\F^{m \times m})^s$ (reproduced by \code{explore.py}). In the small-slope rows ($r = \lfloor \alpha m \rfloor$ with $\alpha < \alpha^*(s)$), the naive identity-scrambler bound $L_{\mathrm{old}}$ is negative while $L_{\mathrm{new}}$ already exceeds $C r \log_2(m+1)$.}\label{tab:thresholds}
\footnotesize
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Regime & $(s, C)$ & $m$ & $r$ & $L_{\mathrm{old}}$ & $L_{\mathrm{new}}$ & $C r \log_2(m+1)$ & Margin \\
\midrule
Full $r = (s-1)m$ & $(3, 1)$ & $12$ & $24$ & $90$ & $90$ & $88.81$ & $1.19$ \\
Full $r = (s-1)m$ & $(3, 10)$ & $333$ & $666$ & $55{,}944$ & $55{,}944$ & $55{,}835.47$ & $108.53$ \\
Full $r = (s-1)m$ & $(4, 1)$ & $8$ & $24$ & $80$ & $80$ & $76.08$ & $3.92$ \\
Full $r = (s-1)m$ & $(10, 1)$ & $4$ & $36$ & $84$ & $84$ & $83.59$ & $0.41$ \\
\midrule
Linear $\alpha = 0.10 < \alpha^*(3) \approx 0.2679$ & $(3, 1)$ & $110$ & $11$ & $-1{,}170$ & $77$ & $74.74$ & $2.26$ \\
Linear $\alpha = 0.05 < \alpha^*(3) \approx 0.2679$ & $(3, 1)$ & $280$ & $14$ & $-10{,}339$ & $119$ & $113.88$ & $5.12$ \\
Linear $\alpha = 0.01 < \alpha^*(3) \approx 0.2679$ & $(3, 5)$ & $13{,}500$ & $135$ & $-29{,}156{,}220$ & $9{,}315$ & $9{,}261.53$ & $53.47$ \\
Linear $\alpha = 0.05 < \alpha^*(4) \approx 0.1716$ & $(4, 1)$ & $100$ & $5$ & $-826$ & $35$ & $33.29$ & $1.71$ \\
Linear $\alpha = 0.005 < \alpha^*(10) \approx 0.0557$ & $(10, 5)$ & $2{,}600$ & $13$ & $-306{,}283$ & $741$ & $737.42$ & $3.58$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{explore.py} and \code{scout.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; Remarks~\ref{rem:conventions} and~\ref{rem:thm7-consequence}, the parenthetical specifications in Corollary~\ref{cor:disproof}, and Section~\ref{subsec:python} are not machine-checked. The author has read the manuscript and checked the Lean statement of Theorem~\ref{thm:dichotomy} against the paper. The author takes full responsibility for the content.

\end{document}